\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\GSO}{\mathrm{GSO}}

\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\inv}{\operatorname{inv}}
\newcommand{\slo}{\mathfrak{sl}}
\newcommand{\sor}{\mathfrak{so}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\papername}{Connected monodromy without a common rational representation}
\hypersetup{pdftitle={\papername},pdfauthor={Christopher D. Long}}
\title{\papername}
\author{Christopher D. Long}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a semisimple rational compatible system of rank \(36\) with connected algebraic monodromy groups. The abstract groups have a common rational form. No rational group with a faithful representation induces all the local pairs. This disproves Conjectures 1.1 and 1.2 of Hui for general semisimple compatible systems. A distinguished simple Lie ideal generates a central simple algebra whose finite invariants force quaternionic multiplication at infinity. A real quadratic commutant would then cut out a real module of dimension \(18\) over \(M_3(\HH)\). For this family, \(m\) copies admit a common model over a number field \(E\) exactly when \(m[E:\Q]\) is even. The construction uses direct summands of the cohomology of products of Jacobians.
\end{abstract}

\section{The rationality question}

For a number field \(K\), let \(G_K=\Gal(\overline K/K)\). A rational compatible system here consists of continuous semisimple representations on \(\Q_\ell\)-spaces \(W_\ell\) for every prime \(\ell\). Outside a fixed finite set of places \(v\) of \(K\), the members with \(\ell\nmid Nv\) are unramified at \(v\) and have the same rational characteristic polynomial of geometric Frobenius. Write \(G_\ell\subset\GL(W_\ell)\) for the Zariski closure. A common rational model of the pairs is a reductive group \(G/\Q\) with a faithful rational representation on \(W\) whose scalar extension to each \(\Q_\ell\) is isomorphic, as a group with representation, to \((G_\ell,W_\ell)\). No compatibility of the local isomorphisms is required.

This definition meets the strict compatibility requirement in \cite[Definition 3.5]{hui}, since inverting Frobenius preserves compatibility. Hui \cite[Conjectures 1.1 and 1.2]{hui} asks for such a model for the full groups and for their identity components, respectively. We give a negative answer even with connected groups. In the finite-field setting Hui \cite[Theorem 1.1]{rationality} obtains a common group form and, under absolute irreducibility, a common representation. For number fields B\"ockle and Hui \cite[Theorem 1.3]{bh} obtain splitting after coefficient enlargement. Our examples quantify the effect of such enlargement on the existence of a common pair.

\begin{theorem}\label{main}
For each even \(g\ge6\) and integer \(j\ge1\) there is a rational compatible system of rank \(2g(2j+1)\), pure of weight \(2j+1\), with connected monodromy, having the following properties.
\begin{enumerate}
\item The abstract groups have a common rational form. Each representation over an algebraic closure has two distinct irreducible constituents of dimension \(g(2j+1)\).
\item For every number field \(E\), the pairs on \(W_\ell^{\oplus m}\otimes_{\Q_\ell} E_\lambda\), at all finite \(\lambda\mid\ell\), have a common \(E\)-model exactly when \(m[E:\Q]\) is even. Here \(m\ge1\).
\item The criterion remains valid on further finite extension of the Galois base field.
\end{enumerate}
One may take \(K=\Q(\zeta_8)\) for the existence assertion. For \(g=6\) we also give specified Jacobians over \(\Q\), using the connectedness field of their product.
\end{theorem}

The obstruction concerns a choice of summand at each prime. There is no claim against rationality for the full cohomology of a smooth projective variety, for the realizations of one rational projector, or for absolutely irreducible systems. The multiplicity questions of \cite{justin,long} concern realization by abelian varieties. Here we must exclude every possible rational model of the pair, including those unrelated to the original Jacobians. The key is to recover two algebras intrinsically from the represented Lie algebra. Compatibility of the Frobenius polynomials will follow by taking a unique monic square root. Recovering the two algebras then rules out any rational realization of that half, even allowing the group to vary. The proof is unconditional.

\section{The two Jacobians}

Put \(D=(-1,-1)_{\Q}\), the quaternion algebra ramified exactly at \(2\) and \(\infty\), and \(F=\Q(\sqrt5)\). Write \(D_\ell=D\otimes\Q_\ell\) and \(F_\ell=F\otimes\Q_\ell\). The latter is allowed to be a product. We use first \'etale cohomology with \(\Q_\ell\)-coefficients, and the similitude character is the action on \(\Q_\ell(-1)\).

\begin{lemma}\label{A}
One can choose a Jacobian \(A/\Q\) of dimension \(g\) with geometric endomorphism algebra \(D\) whose connected monodromy on \(V_\ell=H^1(A_{\overline\Q},\Q_\ell)\) is the base change of
\[
 C_A=Z_{\GSp(V)}(D)^\circ,\qquad V=H^1(A(\C),\Q),
\]
using the canonical polarization. Over an algebraic closure its derived group is \(\SO_g\) acting through two copies of its vector representation. The associative algebra generated by the derived Lie algebra on \(V_\ell\), with identity, is \(M_{g/2}(D_\ell^{\rm op})\).
\end{lemma}
\begin{proof}
Use Cantoral-Farf\'an, Lombardo and Voight \cite[(1.2.2)--(1.2.3), Theorem 1.2.4]{clv}. Their connectedness field is \(\Q(\zeta_8)\). The quaternion generators come from curve automorphisms, so their adjoints are their inverses. Thus Rosati on \(D\) is quaternion conjugation. We identify the opposite algebra acting on cohomology with \(D\) by this involution.

Over an algebraic closure write \(V=U\otimes P\), where \(P\) is the two-dimensional simple module for the split quaternion algebra. The polarization is the tensor of a symmetric form on \(U\) with the alternating form on \(P\), since the adjoint on \(\End(P)\) is symplectic. Hence \(C_A\) is a form of \(\GSO_g\). Connected monodromy is contained in this centralizer and has its dimension by \cite[Theorem 1.2.4(iv),(v)]{clv}. Betti--\'etale comparison identifies the endomorphisms and the polarization. The vector action of \(\sor_g\) generates \(\End(U)\) over the algebraic closure. By descent its envelope is the full centralizer of \(D_\ell\) on \(V_\ell\). The rational space \(V\) is free of rank \(g/2\) over \(D\), giving the asserted matrix algebra.
\end{proof}

\begin{lemma}\label{B}
For \(B=J_0(23)\) the geometric endomorphism algebra is \(F\), defined over \(\Q\). Write \(P_\ell=H^1(B_{\overline\Q},\Q_\ell)\). Its monodromy over \(\Q\) and over every finite extension is the group
\[
 C_B=\{b\in\Res_{F/\Q}\GL_2:\det_F b\in\mathbb G_m\}
\]
after scalar extension. Here \(\mathbb G_m\) is the diagonal scalar torus in \(\Res_{F/\Q}\mathbb G_m\).
\end{lemma}
\begin{proof}
For \(\Gamma_0(23)\) the index is \(24\), there are two cusps and there are no elliptic points since \(23\equiv-1\bmod 12\). Thus the genus is \(1+24/12-2/2=2\). The level-one cusp space in weight two vanishes, so the whole space is new. Put \(f=\eta(z)^2\eta(23z)^2\). The criterion of Newman and cusp order formula of Ligozat, as recalled in \cite[preprint, p.~2]{rw}, give trivial character and order two at both cusps. Indeed both weighted sums are \(48\), and \(23^2\) is a square. The coefficients through degree eight are
\[
 f=q^2-2q^3-q^4+2q^5+q^6+2q^7-2q^8+O(q^9).
\]
For coefficients \(a_n\) the Hecke operator \(T_2\) gives \(a_{2n}+2a_{n/2}\), with nonintegral indices contributing zero. Hence \(T_2f\) starts with \(q-q^2\). In the basis \(f,T_2f\), comparison of the first two coefficients gives
\(T_2=\left(\begin{smallmatrix}0&1\\1&-1\end{smallmatrix}\right)\).
By Mazur \cite[Proposition 2.1]{mazur} the rational endomorphism algebra is generated by commuting Hecke operators. The centralizer of \(T_2\) on rational differentials is already \(\Q[T_2]=F\). The Jacobian has semistable reduction at squarefree level \cite[\S 2]{baker}. Thus all geometric endomorphisms are rational by Ribet \cite[Corollary 1.4]{ribet}.

Rosati fixes \(F\), since the nontrivial involution would violate positivity on \(\sqrt5\). Thus the two embedding spaces are orthogonal symplectic planes with equal determinants. Over an algebraic closure each plane is irreducible for connected monodromy and they are inequivalent, by semisimplicity and the commutant theorem of Faltings \cite{faltings} over a connectedness field. The derived Lie algebra projects onto each \(\slo_2\). A graph between them would identify the two standard modules on the derived group. The connected center acts by the same scalar on both since the determinants agree, contradicting inequivalence. Thus the derived group is the full product. The determinant has infinite image, proving equality with the connected group displayed above. All monodromy already lies in that group.
\end{proof}

\section{A compatible half of a tensor product}

Work over a field where the monodromy of \(A\) is connected and its endomorphisms are defined. In the explicit example below one can also take the connectedness field of \(A\times B\), which works simultaneously by \cite[Proposition 6.14]{lp}. The joint monodromy on the two first cohomologies equals the base change of
\begin{equation}\label{joint}
 J=C_A\times_{\mathbb G_m} C_B
\end{equation}
using the similitude on \(C_A\) and the common determinant on \(C_B\). Indeed the identity component projects onto each connected factor. Its derived Lie algebra is the full sum by the subdirect product lemma, since \(\sor_g\) is simple for \(g\ge6\) and is not of type \(A_1\). The common multiplier has dense image. The fiber product is connected, as its projection to \(C_A\) has connected kernel \(\Res_{F/\Q}\SL_2\). These facts give equality by dimension.

Define
\[
 Y_\ell=\Sym^{2j}_{F_\ell} P_\ell,\qquad
 X_\ell=V_\ell\otimes_{\Q_\ell}Y_\ell,\qquad s=2j+1,
\]
where \(Y_\ell\) is viewed over \(\Q_\ell\) and has dimension \(2s\). This is a rational tensor construction for \(J\), using the corresponding Betti spaces. It is also a summand of ordinary tensor powers: the separability idempotent of \(F\) selects equal embeddings on the \(2j\) factors and symmetrization selects the symmetric power. Thus \(X_\ell\) occurs in degree \(2j+1\) of \(A\times B^{2j}\) by K\"unneth.

\begin{proposition}\label{half}
There are \(\Q_\ell\)-representations \(W_\ell\) with \(X_\ell\simeq W_\ell^{\oplus 2}\) for every prime. They form a semisimple rational compatible system. The monodromy of \(W_\ell\) is abstractly the image of \(J\) on the rational Betti construction, after scalar extension.
\end{proposition}
\begin{proof}
The commuting algebra acting on \(X_\ell\) contains
\[
 D_\ell\otimes_{\Q_\ell} F_\ell\simeq M_2(F_\ell).
\]
For odd \(\ell\), \(D_\ell\) splits. At \(2\), the polynomial \(x^2+x-1\) is irreducible modulo \(2\), so \(F_2\) is the unramified quadratic field. Extension multiplies the local invariant \(1/2\) by two. A diagonal matrix idempotent of rank one over each field factor gives \(W_\ell\), and the two diagonal images are isomorphic by the matrix units. These idempotents commute with monodromy. Its action on a single image has the same kernel as on both. Thus the algebraic image on \(X_\ell\) maps isomorphically to that on \(W_\ell\), proving also connectedness and semisimplicity.

At a common good place of norm \(q_v\), away from the residue characteristic, smooth proper base change and \cite[Theorem~1.6]{deligne} give rational, prime-independent Frobenius polynomials on \(V_\ell\) and \(P_\ell\). The latter polynomial is
\[
 (T^2-aT+q_v)(T^2-bT+q_v).
\]
The unordered pair \(a,b\) is determined by the first two nonleading coefficients, which give \(-(a+b)\) and \(ab+2q_v\). The multiset obtained by taking the symmetric power separately on the two pairs of roots is therefore rational and independent of \(\ell\) away from the residue characteristic. The same holds after tensoring with \(V_\ell\). The characteristic polynomial on \(W_\ell\) is the unique monic square root of the one on \(X_\ell\). Its coefficients are rational by recursive comparison in characteristic zero. Good reduction gives unramifiedness and the Weil bounds give purity with the stated weight.
\end{proof}

\section{An obstruction intrinsic to the pair}

For a representation of a connected reductive group, write its \emph{envelope} on a Lie ideal for the unital associative subalgebra generated by the action of that ideal. It commutes with field extension, since it is spanned by finite products. Taking the centralizer of the whole Lie algebra also commutes with extension, by linear equations.

\begin{lemma}\label{inv}
For the action on \(W_\ell^{\oplus m}\) the geometric derived Lie algebra is
\(\sor_g\oplus\slo_2\oplus\slo_2\). The unique simple ideal of dimension greater than three is defined over \(\Q_\ell\). Its envelope \(\mathcal A_\ell\) and the full Lie commutant \(\mathcal C_\ell\) satisfy
\begin{equation}\label{two}
 \mathcal A_\ell\simeq M_{g/2}(D_\ell^{\rm op}),\qquad
 \mathcal C_\ell\simeq M_m(F_\ell).
\end{equation}
\end{lemma}
\begin{proof}
Over the algebraic closure the two absolute summands for one copy are
\[
 U\otimes\Sym^{2j}P_1,\qquad U\otimes\Sym^{2j}P_2,
\]
where \(U\) is the vector representation and the \(P_i\) are the standard planes for the two distinct \(\slo_2\)'s. Indeed each occurs twice in \(X_\ell\). These irreducibles are distinct because \(j\ge1\). All three ideals act nontrivially. The first is characterized by dimension, hence Galois stable. On \(X_\ell\) its envelope is that of Lemma~\ref{A} tensored with the identity. Restriction to \(W_\ell\) is faithful on this algebra since the other copy is isomorphic. Repeating a module does not change its envelope. Finally \(F_\ell\) acts on the half since it commutes with the idempotent, and it acts faithfully by the two embedding spaces. The commutant for one copy has dimension two by the decomposition. Matrix amplification proves \eqref{two}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for odd-degree fields]
Proposition~\ref{half} and Lemma~\ref{inv} give the first assertion. Suppose a common pair exists over \(E\) of odd degree, on a space \(W\) of dimension \(2gsm\). The derived Lie algebra of the proposed group over an algebraic closure has the same simple factors as at any one finite place. The unique large ideal descends to \(E\). Write \(\mathcal A\) for its envelope and \(Z\) for the center of the full Lie commutant. An isomorphism of represented groups carries the large ideal to the large ideal and conjugates both algebras, even if it interchanges the two small ideals. Formation of the center also commutes with scalar extension by linear equations. Thus at each finite \(\lambda\mid\ell\), \eqref{two} gives
\[
 \mathcal A\otimes_E E_\lambda \simeq M_{g/2}(D^{\rm op}\otimes_\Q E_\lambda),
 \qquad Z\otimes_E E_\lambda\simeq F\otimes_\Q E_\lambda.
\]
In particular \(\mathcal A\) is central simple of degree \(g\) and \(Z\) is quadratic \'etale over \(E\). Quadratic \'etale algebras with the same splitting at all finite places are isomorphic by Chebotarev, applied to the quotient of their quadratic characters. Hence \(Z=EF\) up to isomorphism, since \(E\) has odd degree. At every real place of \(E\), \(Z\) splits.

By the invariant formula for scalar extension and Brauer reciprocity \cite{bhn},
\begin{equation}\label{sum}
 \sum_{\lambda\ \mathrm{finite}}\inv_\lambda(\mathcal A)
 =\frac12\sum_{\lambda\mid2}[E_\lambda:\Q_2]
 =\frac{[E:\Q]}2=\frac12\quad\text{in }\Q/\Z .
\end{equation}
At some real place \(w\) it follows that \(\mathcal A_w=M_{g/2}(\HH)\). The two real idempotents of \(Z_w\) commute with \(\mathcal A_w\) and each cuts out a module of real dimension \(gsm\), since \(W\) is a vector space over the quadratic field \(Z\). Every unital \(M_{g/2}(\HH)\)-module of finite real dimension has dimension divisible by \(2g\). Thus \(sm\) is even and \(m\) is even. In the smallest example this would require \(12\mid18\) for \(m=1\).

Conversely two copies have the rational model on \(X\) from \eqref{joint}. Over \(\Q(i)\) the algebra \(D\) splits, and a rank-one idempotent there gives a common half. At each completion the idempotent is conjugate to the chosen one inside the matrix algebra over the extended quadratic \'etale algebra. Restricting to any finite extension of the Galois base preserves connected monodromy, since a connected algebraic group admits no proper closed subgroup of finite index. The same argument about restriction applies over every coefficient field.
\end{proof}

For odd degree and odd multiplicity, no choice of inner forms at infinity can solve the problem. Formula \eqref{sum} forces a quaternionic place, and the commutant splits at every possible such place. The argument uses the data at every finite prime. Dropping the prime \(2\) would remove the displayed contradiction.

\section{Even-degree coefficient fields}

We prove the remaining direction of Theorem~\ref{main}. Over a real quadratic field \(D\) still ramifies at both real places. We will change the rational form of the group at the real places while keeping the given local pairs at every finite place.

Put \(r=g/2\) and \(A_0=\End_D(V)=M_r(D^{\rm op})\), so \(C_A\subset A_0^\times\). There is a torus \(S\subset C_A\) which is a product of \(r\) norm-one tori of imaginary quadratic fields. To see this, write the polarization as \(\psi\). The form \(\psi(x,iy)\), for a quaternion generator \(i\), is symmetric and nondegenerate. Choose \(x\) with \(\psi(x,ix)\ne0\). The radical on \(Dx\) is \(D\)-stable by the adjoint identity, so vanishes by simplicity. The orthogonal complement is \(D\)-stable too. Induction gives an orthogonal direct sum of \(D\)-lines. On each line the form in left module coordinates is
\[
 (u,v)\longmapsto \operatorname{Trd}(\bar u v a)
\]
for a nonzero pure quaternion \(a\). Indeed it is determined by the linear functional \(\psi(1,-)\) on that line, and alternation forces trace zero. Right multiplication by elements of norm one in \(\Q(a)\) preserves this form. These actions give \(S\). Its scalar subgroup is the diagonal \(\mu_2\), so \(T=S/\mu_2\) acts by conjugation on \(C_A\) and \(A_0\), preserving the inclusion and multiplier.

Let \(E\) have even degree and use these objects over \(E\). In coordinates splitting \(S\), the cocharacter lattice of \(T\) is
\[
 M=\Z^r+\Z h,\qquad h=(1/2,\ldots,1/2).
\]
Indeed the characters trivial on diagonal \(-1\) have even coordinate sum. Choose embeddings of an algebraic closure of \(E\) at the real places. Every real conjugation acts on \(M\) by \(-1\), since all the quadratic fields used for \(S\) are imaginary. At each real place prescribe the cocycle sending conjugation to \(h(-1)\in T(\C)\), with the same \(h\) in this fixed lattice. Prescribe the trivial class at every other place.

These classes come from \(H^1(E,T)\). In detail, the localization sequence for tori due to Kottwitz \cite[2.5--2.6]{kottwitz}, written in cocharacter notation in \cite[\S\S 3.3--3.5 and proof of Theorem~3.6]{borovoi}, says that the obstruction is the sum of the local Tate--Nakayama classes in the torsion subgroup of \(M_{\Gal(\bar E/E)}\), the global coinvariants. At a real place the local group is \(M/2M\) and the class is \(h\bmod 2M\). This description follows on each norm-one circle from \(\R^\times/N_{\C/\R}\C^\times=\{\pm1\}\), then in any basis of \(M\) since conjugation acts by \(-1\). The projections to global coinvariants all send the chosen class to the image of \(h\). This image is killed by two if there is a real place, and the number of real places is even. Thus the sum vanishes, also when there are no real places.

Twist \(C_A\subset A_0^\times\) by such a global cocycle to obtain \(C'_A\subset (A'_0)^\times\) with its multiplier. This means using the given conjugations in the Galois descent of the group and algebra together. All finite local inclusions are unchanged up to isomorphism. At a real place \(h(-1)\) lifts to an element of \(S(\R)\) with all coordinates square roots of \(-1\) in the norm-one circles. Indeed \(2h\) lifts to \((1,\ldots,1)\), which we evaluate at \(i\) to lift \(h(-1)\). Conjugation on the circle coordinates is \(z\mapsto 1/\bar z\), so the lift is real and its square is scalar \(-1\). Hence twisting splits \(A_0\) there. Indeed the boundary of the projective cocycle in \(\operatorname{Br}(\R)\) is represented by the product of this lift with its conjugate, namely \(-1\), the nonzero class. It adds to the class of \(M_r(\HH)\) to give zero. Equivalently, on the complex vector module the original quaternionic antilinear operator squares to \(-1\) and commutes with the real lift, so their product squares to \(1\).

Set \(F_E=F\otimes_\Q E\). Now \(A'_0\otimes_E F_E\) splits at all places, at finite places by the original splitting over \(F_\ell\), and hence globally by \cite{bhn}, component by component. Choose its standard rank \(g\) module \(U'\) over \(F_E\). Form \(J'=C'_A\times_{\mathbb G_m}(C_B)_E\) and take its image on the underlying \(E\)-space of
\[
 U'\otimes_{F_E}\Sym^{2j}_{F_E}(F_E^2).
\]
At every finite place the first module is the unique simple module on each split matrix factor. This is exactly the module selected on \(V_\ell\otimes_{\Q_\ell} F_\ell\) by the rank-one quaternion idempotent of Proposition~\ref{half}, after extension to the completion. Tensoring over \(F_\ell\) with \(Y_\ell\) gives the chosen half. Thus the image with its representation supplies the required common pair for one copy. Direct sums give every multiplicity, completing the proof of Theorem~\ref{main}.

\section{A specified example and arithmetic checks}

Take \(j=1\) and \(A\) the Jacobian of
\[
 y^2=x(x^4-1)\bigl(x^8+1+(x^6+x^2)/2\bigr).
\]
This is the specialization \(g=6,\ a=(1/2,0)\) in \cite[Proposition 4.1.8]{clv}. We verify the required ingredients separately, since the density-one assertion in that paper alone does not certify a chosen point.

First, the quaternion action is generated by the curve maps
\((x,y)\mapsto(-x,iy)\) and \((x,y)\mapsto(1/x,iy/x^7)\).
They square to the hyperelliptic involution and anticommute on the Jacobian. We give details of the two-reduction check of \(\End^0_{\overline\Q}(A)=D\) from \cite{clv}. For \(p=17,41\) the curve has good reduction and both automorphisms are defined over \(\mathbb F_p\). Let \(N_r\) be its point count over \(\mathbb F_{p^r}\). The characteristic polynomial on first cohomology is \(P_p(T)^2\) by the split quaternion action over algebraically closed coefficients. The following table records \(N_r\) and the coefficients of \(T^5,T^4,T^3\) in the monic sextic \(P_p\).
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
\(p\)&\(N_1\)&\(N_2\)&\(N_3\)&\(c_1\)&\(c_2\)&\(c_3\)\\
\midrule
17&14&230&5006&$-2$&$-13$&44\\
41&14&1654&67838&$-14$&91&$-540$\\
\bottomrule
\end{tabular}
\end{center}
Newton's identities use power sums \((p^r+1-N_r)/2\). The roots are stable under \(\alpha\mapsto p/\alpha\) by duality. The nonzero middle coefficient forces the positive reciprocal sign. Thus
\[
 P_p(T)=T^3h_p(T+p/T),\quad
 h_p(X)=X^3+c_1X^2+(c_2-3p)X+c_3-2pc_1.
\]
Both sextics are irreducible and no two distinct roots have root-of-unity ratio. The ancillary file \texttt{Check.py} tests the resultant of \(P_p(X)\) and \(P_p(tX)\) after removing \((t-1)^6\) against all cyclotomic polynomials of degree at most \(30\). The degree bound counts ordered pairs of distinct roots. The counts in the table are computed both by enumeration and by grouping the abscissae according to minimal polynomial. In the latter calculation we use \(\chi_{p^r}(z)=\chi_p(N_{\mathbb F_{p^r}/\mathbb F_p}z)\) for quadratic characters extended by zero, directly from Euler's criterion. The inequality \(\varphi(n)\ge\sqrt{n/2}\), obtained prime power by prime power, reduces the search to \(n\le1800\).

The centralizer of \(D\) in the geometric endomorphism algebra injects under specialization into the centralizer of \(D\) in each geometric reduction algebra. In the latter centralizer every endomorphism commutes with a positive power of Frobenius. The six eigenvalues remain distinct on taking powers, and each two-dimensional eigenspace is a simple module for the split quaternion algebra. Thus the latter centralizer has dimension at most six, by the faithful action of the endomorphism algebra after tensoring with an auxiliary Tate field. It contains the sextic Frobenius field \(L_p=\Q[T]/(P_p)\), so equals that field.

Each \(L_p\) is a totally imaginary quadratic extension of the totally real cubic generated by \(u=T+p/T\), by the Weil bounds and irreducibility. Every cubic subfield admits a real embedding, and extending that embedding to \(L_p\) shows that it must be the real cubic. The two cubic discriminants of the displayed polynomials are \(2^8\cdot17\cdot227\) and \(2^{11}\cdot941\). Their square classes differ. Furthermore a quadratic subfield of \(L_{17}\) would have to be \(\Q(\sqrt{-2})\): the norm of \(u^2-68\) from the cubic is \(-512\), and the norm of a rational square class from a cubic is that same class. But \(P_{17}\) has a simple root \(1\) modulo \(7\), whereas \(-2\) is nonsquare there. Hence \(L_{17}\) embeds into \(\Q_7\) and cannot contain that quadratic field. The common centralizer in characteristic zero is consequently \(\Q\). The double centralizer identity for a central simple subalgebra gives the desired endomorphism algebra.

Finally, Faltings over a connectedness field gives two copies of an irreducible six-dimensional representation, with orthogonal derived action as in Lemma~\ref{A}. We justify that the derived Lie algebra is all of \(\sor_6\). Over an algebraic closure use \(\sor_6\simeq\slo_4\), with the vector module identified with the exterior square of the standard four-space. The four-space must be irreducible for the semisimple subalgebra, since a direct sum decomposition would also split its exterior square. With two simple factors the four-space would be a tensor of two planes, whose exterior square splits. With one simple factor the possibilities are \(\slo_4,\mathfrak{sp}_4,\slo_2\), the last acting by the symmetric cube. Indeed the rank is at most three, and the Weyl dimension formula excludes \(A_2,B_3,C_3,G_2\) in dimension four. In the two proper cases the exterior square contains an invariant line. This proves the assertion, since irreducibility on the connected group implies irreducibility on its derived group by scalar central action. The infinite multiplier gives the full connected similitude group. Lemma~\ref{A} therefore holds for the specified example.

\end{document}